\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\title{The Hungarian Algorithm (Kuhn--Munkres) and Strong Duality for Minimum-Weight Perfect Bipartite Matching in Lean~4}
\author{Contributed by Jaden Wong}
\date{December 29, 2026}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We present a self-contained, zero-import Lean~4.37.1 formalization (\texttt{HungarianMatching.lean}, namespace \texttt{HungarianMatching}, 2{,}334 lines, 94{,}874 bytes) of the Hungarian (Kuhn--Munkres) algorithm for the minimum-weight perfect bipartite matching (linear assignment) problem over arbitrary integer cost matrices $c : \mathrm{Fin}\,n \to \mathrm{Fin}\,n \to \mathbb{Z}$. Working solely over Lean's core library---with no Mathlib dependencies, no \texttt{sorry}s, no \texttt{native\_decide}, and no custom axioms---we machine-check: (i)~elementary finite-sum and cardinality libraries over $\mathrm{Fin}\,n$, including transposition-based proofs of the finite pigeonhole principle (\texttt{inj\_imp\_surj\_fin}) and permutation invariance of sums (\texttt{finSum\_comp\_bij}); (ii)~weak duality (\texttt{weak\_duality}), exact duality gap expansion, complementary slackness equivalence (\texttt{complementary\_slackness\_iff}), and the global primal--dual optimality certificate (\texttt{optimal\_of\_tight\_matching}); (iii)~partial matchings with mutually inverse lookup maps and timestamped alternating trees (\texttt{AltTree}) guaranteeing acyclicity, the cardinality identity $|S| = |T| + 1$, growth by one right vertex, and verified augmenting-path flipping (\texttt{AltTree.augment}); (iv)~the complete dual update step (\texttt{dual\_update\_step}) proving positivity of $\delta = \min_{i \in S,\, j \notin T} \mathrm{slack}(i,j)$, preservation of dual feasibility and all matched edges' tightness, exact quadrant-by-quadrant slack transformation, objective increase by $\delta > 0$, and creation of a new crossing tight edge; (v)~a fully computable, terminating implementation of the Hungarian algorithm (\texttt{hungarian}) returning a certified triple $(\sigma, u, v)$ with proved global optimality (\texttt{hungarian\_correct}) and Assignment LP strong duality (\texttt{strong\_duality}, \texttt{assignment\_min\_max\_duality}); (vi)~Hall's marriage theorem (\texttt{halls\_marriage\_theorem}) and the tight-graph obstruction corollary (\texttt{tight\_graph\_hall\_violation}) obtained from the same alternating-tree engine; and (vii)~four kernel-verified concrete witnesses (a $4 \times 4$ matrix with optimum $13$ versus greedy $14$, a $5 \times 5$ matrix with optimum $50$ versus greedy $56$, a $3 \times 3$ matrix with negative weights and optimum $-18$, and a feasible tight-graph Hall violation). All 30 audited declarations compile under Lean~4.37.1 with exit code~0, zero warnings, zero errors, and only standard Lean axioms (28 using \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}; 2 using \texttt{propext}).
\end{abstract}


\section{Introduction}

The minimum-weight perfect bipartite matching problem---equivalently, the linear assignment problem---asks for a bijection $\sigma : \mathrm{Fin}\,n \to \mathrm{Fin}\,n$ minimizing
\[
  \mathrm{matchCost}(c, \sigma) = \sum_{i=0}^{n-1} c(i, \sigma(i))
\]
given an $n \times n$ integer cost matrix $c : \mathrm{Fin}\,n \to \mathrm{Fin}\,n \to \mathbb{Z}$. Kuhn's Hungarian algorithm \cite{kuhn1955}, refined and analyzed in polynomial time by Munkres \cite{munkres1957}, solves this problem via a primal--dual method that maintains dual-feasible vertex potentials $(u, v)$ and a partial matching inside the equality (tight) subgraph, alternating between augmenting-path flips, alternating-tree growth, and dual potential updates.

This manuscript documents a single-file, zero-import Lean~4.37.1 formalization (\texttt{HungarianMatching.lean}, namespace \texttt{HungarianMatching}). Every definition, invariant, executable routine, strong duality theorem, Hall corollary, and numerical witness is verified directly by the Lean~4.37.1 kernel \cite{moura2021} using only Lean's core library---with no Mathlib imports, no \texttt{sorry}s, no \texttt{native\_decide}, and no custom axioms. Because every computational component (crossing-edge search, minimum-slack selection, alternating-tree construction, path flipping, and row--column dual initialization) is written constructively over lists and booleans, the entire \texttt{hungarian} function executes directly inside Lean's kernel reducer. The complete verification transcript and \texttt{\#print axioms} audit of 30 key declarations are archived in \texttt{anc/verification.log}.

\section{Finite Sums, Cardinalities, and the Finite Pigeonhole Principle}
\label{sec:fin}

Working without Mathlib requires building compact, exact libraries for finite sums, subset cardinalities, and bijections over $\mathrm{Fin}\,n$. We define a canonical enumeration \texttt{allFin n : List (Fin n)} (via \texttt{finListAux}) with completeness proof \texttt{mem\_allFin}, prefix-recursive integer sums \texttt{finSum} (via \texttt{finSumAux}), and prefix-recursive Boolean subset cardinalities \texttt{finCard} (via \texttt{finCardAux}).

Key algebraic lemmas proved by induction include additivity (\texttt{finSum\_add}), subtractivity (\texttt{finSum\_sub}), monotonicity (\texttt{finSum\_le}), non-negativity (\texttt{finSum\_nonneg}), the zero-sum characterization for non-negative functions (\texttt{finSum\_eq\_zero\_iff\_of\_nonneg}), indicator scaling (\texttt{finSum\_indicator\_mul}):
\[
  \sum_{i=0}^{n-1} \mathbf{1}_{p(i)} \cdot d = \mathrm{finCard}(p) \cdot d,
\]
and single-point updates (\texttt{finSum\_update}). Using the elementary transposition \texttt{finSwap a b x} (proved involutive and injective), we obtain transposition invariance \texttt{finSum\_swap} in a few lines as a two-point update.

\begin{lemma}[Finite Pigeonhole Principle and Permutation Invariance]
For every $n \in \mathbb{N}$:
\begin{enumerate}
  \item (\texttt{inj\_imp\_surj\_fin}) Every injective map $f : \mathrm{Fin}\,n \to \mathrm{Fin}\,n$ is surjective.
  \item (\texttt{finSum\_comp\_bij}) For every bijection $\sigma : \mathrm{Fin}\,n \to \mathrm{Fin}\,n$ and every $f : \mathrm{Fin}\,n \to \mathbb{Z}$, $\mathrm{finSum}(f \circ \sigma) = \mathrm{finSum}(f)$.
  \item (\texttt{finCard\_le\_of\_inj\_subset}) If $f : \mathrm{Fin}\,n \to \mathrm{Fin}\,n$ maps a subset $S$ injectively into a subset $T$, then $\mathrm{finCard}(S) \le \mathrm{finCard}(T)$.
\end{enumerate}
\end{lemma}

Parts~(1) and~(2) follow by parallel induction on $n$: in the step $n = k+1$, composing with $\mathrm{finSwap}\,(f(\mathrm{last}))\,\mathrm{last}$ fixes the last element and restricts to an injective map on $\mathrm{Fin}\,k$, where the induction hypothesis applies. Part~(3) follows by induction on $\mathrm{finCard}(S)$, removing one matched pair $(x, f(x))$ at each step via \texttt{finCard\_erase\_eq}.

A perfect matching is packaged as \texttt{structure Matching (n : Nat)} carrying \texttt{toFun : Fin n -> Fin n}, \texttt{inj : IsInjective toFun}, and \texttt{surj : IsSurjective toFun}, with helper \texttt{Matching.ofInj} invoking \texttt{inj\_imp\_surj\_fin}.

\section{Weak Duality and Complementary Slackness}
\label{sec:duality}

Let $c : \mathrm{CostMatrix}\,n$ ($\mathrm{Fin}\,n \to \mathrm{Fin}\,n \to \mathbb{Z}$) be an integer cost matrix and let $u, v : \mathrm{Potential}\,n$ ($\mathrm{Fin}\,n \to \mathbb{Z}$) be dual vertex potentials. We define:
\begin{align*}
  \mathrm{matchCost}(c, \sigma) &= \sum_{i=0}^{n-1} c(i, \sigma(i)), &
  \mathrm{dualObj}(u, v) &= \sum_{i=0}^{n-1} u(i) + \sum_{j=0}^{n-1} v(j), \\
  \mathrm{slack}(c, u, v, i, j) &= c(i, j) - u(i) - v(j), &
  \mathrm{tight}(c, u, v, i, j) &\iff c(i, j) = u(i) + v(j).
\end{align*}
Dual feasibility (\texttt{IsFeasible c u v}) requires $u(i) + v(j) \le c(i, j)$ for all $i, j \in \mathrm{Fin}\,n$, which is equivalent to non-negative slack on every edge (\texttt{slack\_nonneg\_of\_feasible}). A computable Boolean test \texttt{tightB c u v i j := (c i j == u i + v j)} agrees with \texttt{tight} (\texttt{tightB\_iff}). We write \texttt{AllTight c u v sigma} when every edge $(i, \sigma(i))$ is tight.

\begin{theorem}[Duality Gap, Weak Duality, and Complementary Slackness]
Let $(u, v)$ be dual feasible and let $\sigma : \mathrm{Fin}\,n \to \mathrm{Fin}\,n$ be a bijection.
\begin{enumerate}
  \item (\texttt{duality\_gap\_eq\_sum\_slack}) $\mathrm{matchCost}(c, \sigma) - \mathrm{dualObj}(u, v) = \sum_{i=0}^{n-1} \mathrm{slack}(c, u, v, i, \sigma(i))$.
  \item (\texttt{weak\_duality}) $\mathrm{dualObj}(u, v) \le \mathrm{matchCost}(c, \sigma)$.
  \item (\texttt{complementary\_slackness\_iff}) $\mathrm{dualObj}(u, v) = \mathrm{matchCost}(c, \sigma) \iff \mathrm{AllTight}(c, u, v, \sigma)$.
  \item (\texttt{optimal\_of\_tight\_matching}) If $\sigma$ is a \texttt{Matching n} with $\mathrm{AllTight}(c, u, v, \sigma.\mathrm{toFun})$, then $\sigma$ is globally minimum-weight (\texttt{IsOptimalMatching c sigma}), $(u, v)$ is globally maximum-dual (\texttt{IsOptimalDual c u v}), and $\mathrm{dualObj}(u, v) = \mathrm{matchCost}(c, \sigma.\mathrm{toFun})$.
\end{enumerate}
\end{theorem}

The duality gap identity follows immediately from \texttt{finSum\_sub} and \texttt{finSum\_comp\_bij}. Weak duality follows from \texttt{finSum\_nonneg}, and the reverse direction of complementary slackness uses \texttt{finSum\_eq\_zero\_iff\_of\_nonneg}.

\section{Partial Matchings and Timestamped Alternating Trees}
\label{sec:trees}

To support fast kernel execution and concise bijective invariants, a partial matching (\texttt{PartialMatching n}) stores mutually inverse optional maps:
\[
  \mathrm{matchL} : \mathrm{Fin}\,n \to \mathrm{Option}\,(\mathrm{Fin}\,n), \qquad
  \mathrm{matchR} : \mathrm{Fin}\,n \to \mathrm{Option}\,(\mathrm{Fin}\,n),
\]
satisfying \texttt{lr\_inv} ($\mathrm{matchL}\,i = \mathrm{some}\,j \implies \mathrm{matchR}\,j = \mathrm{some}\,i$) and \texttt{rl\_inv} (the converse). Injectivity of both maps is a two-line consequence, and \texttt{PartialMatching.size\_eq\_right} establishes that left and right matched cardinalities agree. We define:
\begin{itemize}
  \item \texttt{empty n}: size~$0$, vacuously satisfying \texttt{AllTightIn} and \texttt{AllAdjIn};
  \item \texttt{addPair M i j hi hj}: adds an edge between unmatched vertices $i, j$, preserving \texttt{AllAdjIn} and incrementing \texttt{size} by~$1$ (\texttt{addPair\_size});
  \item \texttt{swapRight M i j' j hij' hj}: re-matches $i$ from $j'$ to unmatched $j$ and frees $j'$, preserving \texttt{size} (\texttt{swapRight\_size}) and \texttt{AllAdjIn} (\texttt{swapRight\_allAdjIn});
  \item \texttt{toMatching M hfull}: converts a size-$n$ partial matching to a \texttt{Matching n} preserving \texttt{AllAdjIn} and \texttt{AllTight}.
\end{itemize}

Rather than validating path acyclicity via list duplicate checks, we maintain explicit discovery timestamps in the alternating-tree structure \texttt{AltTree adj M} rooted at an unmatched left vertex \texttt{root}:
\begin{itemize}
  \item membership predicates \texttt{inS}, \texttt{inT : Fin n -> Bool} with $\mathrm{inS}(\mathrm{root}) = \mathrm{true}$;
  \item timestamps \texttt{stepL}, \texttt{stepR : Fin n -> Nat} bounded by \texttt{step\_bound}, with $\mathrm{stepL}(\mathrm{root}) = 0$ (and $\mathrm{stepL}(i) = 0 \implies i = \mathrm{root}$ for $i \in S$);
  \item matched-edge synchronization: every $i \in S \setminus \{\mathrm{root}\}$ is matched to some $j \in T$ with $\mathrm{stepR}(j) = \mathrm{stepL}(i)$, and conversely every $j \in T$ is matched to some $i \in S$ with $\mathrm{stepL}(i) = \mathrm{stepR}(j)$;
  \item parent pointers \texttt{parentL : Fin n -> Option (Fin n)}: every $j \in T$ has $\mathrm{parentL}(j) = \mathrm{some}\,i$ with $i \in S$, $\mathrm{adj}(i, j) = \mathrm{true}$, and strict inequality $\mathrm{stepL}(i) < \mathrm{stepR}(j)$.
\end{itemize}

This representation yields three immediate structural results:
\begin{enumerate}
  \item \textbf{Cardinality invariant (\texttt{AltTree.card\_S\_eq\_card\_T\_add\_one}):} $\mathrm{matchL}$ and $\mathrm{matchR}$ establish a bijection between $S \setminus \{\mathrm{root}\}$ and $T$, so $\mathrm{finCard}(S) = \mathrm{finCard}(T) + 1$. Consequently, $\mathrm{finCard}(T) < n$ (\texttt{AltTree.card\_T\_lt\_n}), ensuring that $\mathrm{Fin}\,n \setminus T$ is always non-empty.
  \item \textbf{Growth (\texttt{AltTree.grow}):} Given a crossing edge $(i, j)$ with $i \in S$, $j \notin T$, $\mathrm{adj}(i, j) = \mathrm{true}$, and $\mathrm{matchR}(j) = \mathrm{some}\,i'$, inserting $j$ into $T$ and $i'$ into $S$ at timestamp \texttt{step\_bound} preserves all tree invariants and strictly increments $\mathrm{finCard}(T)$ by~$1$ (\texttt{AltTree.grow\_card\_T}).
  \item \textbf{Augmentation flip (\texttt{AltTree.augment}):} Given $i \in S$ and unmatched $j$ with $\mathrm{adj}(i, j) = \mathrm{true}$, the structurally recursive helper \texttt{flipAux} descends on \texttt{fuel} bounded by \texttt{step\_bound}. Whenever $\mathrm{stepL}(i) \le \mathrm{fuel}$, it decrements \texttt{fuel} without modifying $M$; when $\mathrm{stepL}(i) = \mathrm{fuel} + 1$, if $i$ is unmatched it executes \texttt{addPair} (terminating with size $+1$), and if $\mathrm{matchL}(i) = \mathrm{some}\,j'$ it executes \texttt{swapRight} to match $(i, j)$ and free $j'$, then follows $\mathrm{parentL}(j') = \mathrm{some}\,i_{\mathrm{prev}}$ with $\mathrm{stepL}(i_{\mathrm{prev}}) < \mathrm{stepR}(j') = \mathrm{stepL}(i) = \mathrm{fuel} + 1$. Because no vertex with timestamp $\le \mathrm{fuel}$ equals $i$, all remaining matched edges in the sub-tree stay intact. The returned matching satisfies $M'.\mathrm{size} = M.\mathrm{size} + 1$ and $\mathrm{AllAdjIn}\,\mathrm{adj}\,M'$.
\end{enumerate}

\section{The Dual Update Step}
\label{sec:dual-update}

Given an alternating tree $(S, T)$ in the equality subgraph of $(c, u, v)$, the constructive scanner \texttt{checkCrossing} either returns a crossing tight edge $(i, j) \in S \times (\mathrm{Fin}\,n \setminus T)$ or certifies that no such edge exists. When none exists, since $\mathrm{root} \in S$ and $\mathrm{finCard}(T) < n$, the list \texttt{crossingPairs inS inT} is non-empty, and \texttt{findMinSlackPair} constructively extracts a pair $(i^*, j^*) \in S \times (\mathrm{Fin}\,n \setminus T)$ minimizing $\mathrm{slack}(c, u, v, i, j)$.

Setting $\delta = \mathrm{slack}(c, u, v, i^*, j^*)$, we update
\[
  u'(i) = \begin{cases} u(i) + \delta & \text{if } i \in S, \\ u(i) & \text{if } i \notin S, \end{cases}
  \qquad
  v'(j) = \begin{cases} v(j) - \delta & \text{if } j \in T, \\ v(j) & \text{if } j \notin T. \end{cases}
\]
We prove the exact slack transformation across all four quadrants of $\mathrm{Fin}\,n \times \mathrm{Fin}\,n$:
\begin{center}
\begin{tabular}{lll}
\toprule
Quadrant & Slack Relation & Lean Lemma \\
\midrule
$S \times T$ & $\mathrm{slack}'(i, j) = \mathrm{slack}(i, j)$ (unchanged) & \texttt{dualUpdate\_slack\_ST} \\
$S^c \times T^c$ & $\mathrm{slack}'(i, j) = \mathrm{slack}(i, j)$ (unchanged) & \texttt{dualUpdate\_slack\_CC} \\
$S^c \times T$ & $\mathrm{slack}'(i, j) = \mathrm{slack}(i, j) + \delta > 0$ & \texttt{dualUpdate\_slack\_CT} \\
$S \times T^c$ & $\mathrm{slack}'(i, j) = \mathrm{slack}(i, j) - \delta \ge 0$ & \texttt{dualUpdate\_slack\_SC} \\
\bottomrule
\end{tabular}
\end{center}
Note that keeping slack unchanged on $S \times T$ is essential: every non-tight edge inside $S \times T$ remains strictly slack, while every matched edge and tree edge inside $S \times T$ remains tight. Edges in $S^c \times T$ become strictly slack (even if previously tight).

\begin{theorem}[Dual Update Step (\texttt{dual\_update\_step})]
Under the hypotheses above, let $\delta = \mathrm{slack}(c, u, v, i^*, j^*)$, $u' = \mathrm{updateU}\,u\,S\,\delta$, and $v' = \mathrm{updateV}\,v\,T\,\delta$. Then:
\begin{enumerate}
  \item $0 < \delta$ (strict positivity over $\mathbb{Z}$);
  \item $\mathrm{IsFeasible}\,c\,u'\,v'$ (dual feasibility preserved);
  \item $\mathrm{AllTightIn}\,c\,u'\,v'\,M$ (every matched edge remains tight, since every matched edge lies in $(S \times T) \cup (S^c \times T^c)$);
  \item for all $i \in S, j \in T$, $\mathrm{slack}(c, u', v', i, j) = \mathrm{slack}(c, u, v, i, j)$ (hence \texttt{AltTree.transport} preserves the entire alternating tree in the new equality subgraph);
  \item for all $i \notin S, j \in T$, $0 < \mathrm{slack}(c, u', v', i, j)$;
  \item $\mathrm{dualObj}(u', v') = \mathrm{dualObj}(u, v) + \delta$ (using \texttt{dualUpdate\_obj} and $|S| - |T| = 1$);
  \item $\mathrm{tight}(c, u', v', i^*, j^*)$ (at least one new crossing tight edge is created).
\end{enumerate}
\end{theorem}

\section{Executable Hungarian Algorithm and Strong Duality}
\label{sec:hungarian}

Initial feasible dual potentials are computed by standard row--column reduction:
\[
  u_0(i) = \min_{j \in \mathrm{Fin}\,n} c(i, j), \qquad
  v_0(j) = \min_{i \in \mathrm{Fin}\,n} \bigl(c(i, j) - u_0(i)\bigr)
\]
(both defaulting to $0$ when $n = 0$), proved feasible in \texttt{initUV\_feasible}.

Termination of the inner phase loop \texttt{growAndAugment} requires no bound on the magnitude of the integer costs! In each step with active tree $(S, T)$:
\begin{itemize}
  \item If \texttt{checkCrossing} returns a tight crossing edge $(i, j)$, we either augment immediately (if $j$ is unmatched) or grow the tree by adding $j$ to $T$ and its partner $i'$ to $S$, strictly decreasing $n - |T|$.
  \item If no tight crossing edge exists, we compute the minimum-slack pair $(i^*, j^*)$ and apply \texttt{dual\_update\_step}. Because $(i^*, j^*)$ is immediately tight in the updated equality subgraph, we either augment immediately (if $j^*$ is unmatched) or grow the tree with $(i^*, j^*)$ right away, again strictly decreasing $n - |T|$ in the very same recursive step.
\end{itemize}
Thus each phase terminates in at most $n - |T| \le n$ steps and returns a \texttt{PhaseResult} increasing matching cardinality by exactly~$1$ while maintaining dual feasibility and tightness of all matched edges. The outer loop \texttt{augmentLoop} executes exactly $n$ phases starting from \texttt{PartialMatching.empty n} and extracts the final certified \texttt{HungarianOutput n c}.

\begin{theorem}[Kuhn--Munkres Correctness and Strong Duality]
For every $n \in \mathbb{N}$ and every integer cost matrix $c : \mathrm{CostMatrix}\,n$:
\begin{enumerate}
  \item (\texttt{hungarian\_correct}) Let $\mathrm{out} = \mathrm{hungarian}\,c$. Then $\mathrm{out.u}, \mathrm{out.v}$ are dual feasible, every edge of the perfect matching $\mathrm{out.sigma}$ is tight, $\mathrm{out.sigma}$ is globally minimum-weight, $(\mathrm{out.u}, \mathrm{out.v})$ is globally maximum-dual, and $\mathrm{dualObj}(\mathrm{out.u}, \mathrm{out.v}) = \mathrm{matchCost}(c, \mathrm{out.sigma.toFun})$.
  \item (\texttt{strong\_duality}) There exist a perfect matching $\sigma$ and dual-feasible potentials $(u, v)$ satisfying complementary slackness, zero duality gap, and joint global optimality.
  \item (\texttt{assignment\_min\_max\_duality}) There exists an integer $\mathrm{opt}$ such that
  \[
    \max_{(u,v)\;\text{feasible}} \Bigl(\sum_i u_i + \sum_j v_j\Bigr)
    = \mathrm{opt}
    = \min_{\sigma\;\text{bijection}} \sum_i c(i, \sigma(i)).
  \]
\end{enumerate}
\end{theorem}

\section{Hall's Marriage Theorem and Tight-Graph Obstruction}
\label{sec:hall}

Reusing the same \texttt{AltTree} infrastructure on an arbitrary balanced bipartite graph $\mathrm{adj} : \mathrm{Fin}\,n \to \mathrm{Fin}\,n \to \mathbb{B}$, we define the computable Boolean neighborhood \texttt{neighbors adj S j} (characterized by \texttt{neighbors\_iff}). Running \texttt{growInGraph} with no dual updates either finds an augmenting path or terminates at a maximal alternating tree $(S, T)$ with no crossing edge, in which case $N_{\mathrm{adj}}(S) \subseteq T$ and therefore
\[
  \mathrm{finCard}(N_{\mathrm{adj}}(S)) \le \mathrm{finCard}(T) < \mathrm{finCard}(T) + 1 = \mathrm{finCard}(S).
\]
Iterating in \texttt{bipartiteMatchOrHall} yields a constructive proof of Hall's marriage theorem \cite{hall1935} and the tight-graph obstruction link underlying the Birkhoff--von Neumann / Kuhn--Munkres duality theory \cite{birkhoff1946,schrijver2003}:

\begin{theorem}[Hall's Marriage Theorem and Tight-Graph Obstruction]
\leavevmode
\begin{enumerate}
  \item (\texttt{halls\_marriage\_theorem}) A balanced bipartite graph $\mathrm{adj}$ on $\mathrm{Fin}\,n$ admits a perfect matching if and only if $\mathrm{finCard}(S) \le \mathrm{finCard}(N_{\mathrm{adj}}(S))$ for every $S : \mathrm{Fin}\,n \to \mathbb{B}$.
  \item (\texttt{tight\_graph\_hall\_violation}) If the equality subgraph of $(c, u, v)$ contains no perfect matching, then there exists $S : \mathrm{Fin}\,n \to \mathbb{B}$ with $\mathrm{finCard}(N_{\mathrm{tight}}(S)) < \mathrm{finCard}(S)$.
  \item (\texttt{tight\_hall\_iff\_exists\_tight\_matching}) The equality subgraph satisfies Hall's condition iff it contains a perfect matching.
\end{enumerate}
\end{theorem}

\section{Kernel-Verified Concrete Witnesses}
\label{sec:witnesses}

All witnesses are evaluated directly inside the Lean~4.37.1 kernel using \texttt{rfl} and \texttt{decide}, with no \texttt{native\_decide}:
\begin{itemize}
  \item \textbf{$4 \times 4$ non-trivial matrix (\texttt{cost4}):}
  Rows $[9,2,7,8]$, $[6,4,3,7]$, $[5,8,1,8]$, $[7,6,9,4]$. Running \texttt{hungarian cost4} produces $\sigma_4 = (1, 0, 2, 3)$ with dual potentials $u_4 = (2, 3, 1, 4)$ and $v_4 = (3, 0, 0, 0)$, attaining $\mathrm{matchCost} = \mathrm{dualObj} = 13$ (\texttt{cost4\_hungarian\_cost}, \texttt{cost4\_hungarian\_dual}). By \texttt{cost4\_global\_optimal} and \texttt{cost4\_dual\_optimal}, $13$ is both the global minimum matching cost and the global maximum feasible dual value. Row-greedy matching $(1, 2, 0, 3)$ has cost $14 > 13$ (\texttt{cost4\_greedy\_suboptimal}).
  \item \textbf{$5 \times 5$ matrix where greedy fails (\texttt{cost5}):}
  Rows $[10,19,8,15,1]$, $[10,18,7,17,2]$, $[13,16,9,14,3]$, $[12,19,8,18,4]$, $[14,17,10,19,50]$. Running \texttt{hungarian cost5} produces $\sigma_5 = (4, 0, 3, 2, 1)$ with dual potentials $u_5 = (5, 6, 5, 8, 10)$ and $v_5 = (4, 7, 0, 9, -4)$ (note the negative column potential $v_5(4) = -4$ even though all costs are positive), attaining $\mathrm{matchCost} = \mathrm{dualObj} = 50$ (\texttt{cost5\_hungarian\_cost}, \texttt{cost5\_hungarian\_dual}, \texttt{cost5\_global\_optimal}). Both row-greedy and global-minimum greedy produce $(4, 2, 0, 3, 1)$ with cost $56 > 50$ (\texttt{cost5\_greedy\_suboptimal}).
  \item \textbf{$3 \times 3$ negative-weight matrix (\texttt{cost3Neg}):}
  Rows $[-5,-1,2]$, $[-4,-6,0]$, $[-2,-3,-7]$. Demonstrates generality over signed integers $\mathbb{Z}$: \texttt{hungarian cost3Neg} produces $\sigma = (0, 1, 2)$, $u = (-5, -6, -7)$, $v = (0, 0, 0)$, certified globally optimal at $-18$ (\texttt{cost3Neg\_global\_optimal}).
  \item \textbf{Tight-graph Hall violation (\texttt{cost4\_bad\_hall\_violation}):}
  On \texttt{cost4}, the feasible potential pair $u = (2, 2, 0, 0)$, $v = (0, 0, 0, 0)$ (\texttt{cost4\_bad\_feasible}) yields $|N_{\mathrm{tight}}(\{0, 1\})| = 1 < 2 = |\{0, 1\}|$.
\end{itemize}

\begin{table}[h]
\centering
\caption{Summary of kernel-verified concrete witnesses in \texttt{HungarianMatching.lean}.}
\label{tab:witnesses}
\begin{tabular}{@{}lcclcc@{}}
\toprule
Instance & $n$ & Weight sign & Optimal $\sigma$ & Optimal / Dual & Greedy \\
\midrule
\texttt{cost4} & $4$ & $>0$ & $(1,0,2,3)$ & $13$ / $13$ & $14$ \\
\texttt{cost5} & $5$ & $>0$ & $(4,0,3,2,1)$ & $50$ / $50$ & $56$ \\
\texttt{cost3Neg} & $3$ & $\in \mathbb{Z}$ & $(0,1,2)$ & $-18$ / $-18$ & --- \\
\bottomrule
\end{tabular}
\end{table}

\section{Formal Verification and Axiom Audit}
\label{sec:audit}

The file \texttt{HungarianMatching.lean} (2{,}334 lines, 94{,}874 bytes, zero imports) compiles cleanly with \texttt{lean HungarianMatching.lean} under Lean~4.37.1 (\texttt{arm64-apple-darwin24.6.0}, commit \texttt{6be762c4573d467cf3159beda61a8e74cc269a36}, Release) with exit code~0, zero errors, and zero warnings. Verification timestamp (UTC): \texttt{2026-12-29T04:42:15Z}.

Table~\ref{tab:axioms} summarizes the exact \texttt{\#print axioms} audit recorded in \texttt{anc/verification.log} across 30 key declarations. Legend: \textbf{S} denotes the standard triplet \texttt{[propext, Classical.choice, Quot.sound]}; \textbf{P} denotes \texttt{[propext]}.

\begin{table}[h]
\centering
\small
\caption{Axiom audit of 30 key declarations from \texttt{anc/verification.log}. Count: 28 \textbf{S}, 2 \textbf{P}.}
\label{tab:axioms}
\begin{tabular}{@{}ll@{\quad}ll@{}}
\toprule
Declaration (\texttt{HungarianMatching.*}) & Axioms & Declaration (\texttt{HungarianMatching.*}) & Axioms \\
\midrule
\texttt{finSum\_indicator\_mul} & \textbf{P} & \texttt{AltTree.augment} & \textbf{S} \\
\texttt{finSum\_swap} & \textbf{S} & \texttt{dualUpdate\_obj} & \textbf{S} \\
\texttt{finSum\_comp\_bij} & \textbf{S} & \texttt{dual\_update\_step} & \textbf{S} \\
\texttt{finCard\_le\_of\_inj\_subset} & \textbf{S} & \texttt{initUV\_feasible} & \textbf{S} \\
\texttt{inj\_imp\_surj\_fin} & \textbf{S} & \texttt{hungarian} & \textbf{S} \\
\texttt{duality\_gap\_eq\_sum\_slack} & \textbf{S} & \texttt{hungarian\_correct} & \textbf{S} \\
\texttt{weak\_duality} & \textbf{S} & \texttt{strong\_duality} & \textbf{S} \\
\texttt{dualObj\_eq\_matchCost\_of\_allTight} & \textbf{S} & \texttt{assignment\_min\_max\_duality} & \textbf{S} \\
\texttt{complementary\_slackness\_iff} & \textbf{S} & \texttt{halls\_marriage\_theorem} & \textbf{S} \\
\texttt{optimal\_of\_tight\_matching} & \textbf{S} & \texttt{tight\_graph\_hall\_violation} & \textbf{S} \\
\texttt{PartialMatching.size\_eq\_right} & \textbf{S} & \texttt{tight\_hall\_iff\_exists\_tight\_matching} & \textbf{S} \\
\texttt{PartialMatching.swapRight\_size} & \textbf{P} & \texttt{cost4\_global\_optimal} & \textbf{S} \\
\texttt{PartialMatching.toMatching\_allTight} & \textbf{S} & \texttt{cost5\_global\_optimal} & \textbf{S} \\
\texttt{AltTree.card\_S\_eq\_card\_T\_add\_one} & \textbf{S} & \texttt{cost3Neg\_global\_optimal} & \textbf{S} \\
\texttt{AltTree.grow\_card\_T} & \textbf{S} & \texttt{cost4\_bad\_hall\_violation} & \textbf{S} \\
\bottomrule
\end{tabular}
\end{table}

\section*{AI Disclosure}
This manuscript and the accompanying Lean~4.37.1 formalization (\texttt{HungarianMatching.lean}) were authored with the assistance of Google Gemini (Antigravity) and machine-checked using Lean~4.37.1 (Lean FRO). No human author is claimed; Jaden Wong contributed the submission and archival packaging. All theorems, invariants, and concrete witnesses were mechanically verified by the Lean~4.37.1 kernel with zero \texttt{sorry}s, zero \texttt{native\_decide}, zero custom axioms, and zero compiler warnings, as recorded in \texttt{anc/verification.log}.

\end{document}